\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,62,107}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Improved Bounds for Ruzsa--Szemer\'edi Graphs with Linear-Size Induced Matchings},
            pdfauthor={Yuichi Yoshida}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Ent}{\mathsf H}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dist}{dist}
\newcommand{\eps}{\varepsilon}
\newcommand{\RS}{\operatorname{RS}}
\title{Improved Bounds for Ruzsa--Szemer\'edi Graphs\\
with Linear-Size Induced Matchings}
\author{Yuichi Yoshida\\[2pt]
  \normalsize National Institute of Informatics\\
  \small \href{mailto:yyoshida@nii.ac.jp}{\texttt{yyoshida@nii.ac.jp}}}
\date{}

\begin{document}
\maketitle
\vspace{-2.5em}
\begin{abstract}
How many edge-disjoint induced matchings of size at least $\varepsilon n$
can a graph on $n$ vertices contain? For every fixed $0<\varepsilon<1/4$,
we prove that this number is at most
\[
 n\exp\big(-\Omega_{\varepsilon}((\log n)^\delta)\big),\qquad
 \delta=2^{-\lfloor\log_2(1/(2\varepsilon))\rfloor}\ge 2\varepsilon.
\]
In particular, this number is $o(n/(\log n)^A)$ for every fixed $A>0$.
\end{abstract}

\section{Introduction}

A matching in a graph is \emph{induced} if its endpoints span
precisely its edges. Throughout, $n\ge1$ and $\eps>0$. Write
$\RS_\eps(n)$ for the largest number of edge-disjoint induced matchings
of size at least $\eps n$ in a simple graph on $n$ vertices. We include
isolated vertices in $n$. Deleting edges outside the matchings preserves
inducedness, so we may assume that the matchings partition the
edge set. We call the resulting graph a Ruzsa--Szemer\'edi graph
and use the index of a matching as its \emph{color}. To apply a result
for matchings of equal size, we may keep exactly $\lceil\eps n\rceil$
edges of each color.

The behavior changes at $\eps=1/4$. Above this threshold, the
number of colors is bounded in terms of $\eps$ alone, an observation
of Alon reported by Fox, Huang and Sudakov~\cite[Section~1]{FHS}.
Fox, Huang and Sudakov determined the largest possible ratio
of matching size to $n$ for a given number of colors. At
$\eps=1/4$ they proved an $O(\log n)$ upper bound on the number
of colors~\cite[Theorems~1.2 and~1.3]{FHS}. More recently, Jin,
Xiao, Li and Xiao~\cite[Theorem~1.1]{JXLX} proved that if the edges
of an $N$-vertex graph partition into $t$ induced matchings of size
$N/4$, then $t+V/24\le 2\log_2 N+2$, where $V$ is the variance of
the degree of a uniformly chosen vertex. Song~\cite[Theorem~3.5]{Song}
increased the coefficient of $V$ to $9/8$. To apply these results
at $\eps=1/4$, keep $\lceil n/4\rceil$ edges of each color and add
isolated vertices to reach $N=4\lceil n/4\rceil$.

For each fixed $0<\eps<1/4$, a variation~\cite[Section~1]{FHS}
of the construction of Fischer et al.~\cite{FLN} gives examples
with $n^{\Omega_\eps(1/\log\log n)}$ colors. In this range even
an upper bound of the form $O_\eps(n^{1-c_\eps})$ for some
$c_\eps>0$ remains open. We prove that the ratio $n/\RS_\eps(n)$
grows faster than every fixed power of $\log n$.

\paragraph{Previous upper bounds.}
The $(6,3)$-theorem of Ruzsa and Szemer\'edi~\cite{RS} implies
$\RS_\eps(n)=o(n)$ for each fixed $\eps>0$. Ma and Xie
\cite[Corollary~1.3]{MX} bounded the number of triples on $N$
points with no three distinct triples spanning at most six points
by $O(N^2/\log\log N)$. This gives
\begin{equation}\label{eq:baseline}
                    \RS_\eps(n)=O_\eps(n/\log\log n).
\end{equation}
Start with $t$ colors. A random bipartition cuts half the edges
in expectation, so we can keep at least $t\eps n/2$ crossing
edges. Add one point for each of the original $t$ colors and turn
each remaining edge into a triple by adjoining its color.

Any two triples meet in at most one point since each color is
a matching. If three triples span at most six points, all three
pairs must intersect and the intersection points must be distinct
(a common point would give seven points in the union).
One of the intersections must be a color, since otherwise the
three crossing edges form a triangle. If the first two triples
share a color, the edge in the third joins endpoints of two
distinct edges of that color, contradicting inducedness.
The original graph has $t\eps n\le\binom n2$, so the number of
points is $N=n+t=O_\eps(n)$. Applying the bound of Ma and Xie
to these triples gives $t\eps n/2=O(N^2/\log\log N)$, proving
\eqref{eq:baseline}.

For fixed $1/5<\eps<1/4$, Fox, Huang and Sudakov
\cite[Theorem~1.4]{FHS} proved $\RS_\eps(n)=O_\eps(n/\log n)$.
For $\eps$ sufficiently close to $1/4$ from below, they improved
the denominator to $(\log n)\,2^{\Omega(\log^* n)}$
\cite[Theorem~1.5]{FHS}, where $\log^* n$ is the number of
iterations of the binary logarithm needed to reach a value at
most one.

\paragraph{Our result.}
The improvement concerns $0<\eps<1/4$. The proof applies to
the whole range $0<\eps\le1/2$. We first bound $\log t$ in terms
of $\log(2+n/t)$, the natural starting point for our iteration,
and then solve for $t$. All logarithms are to base two unless
written $\ln$.

\begin{theorem}\label{th:main}
Let $0<\eps\le1/2$ and $k=\lfloor\log(1/(2\eps))\rfloor$.
There is a constant $C_\eps>0$ such that if a graph on $n$ vertices
contains $t\ge1$ edge-disjoint induced matchings of size at least
$\eps n$, then
\begin{equation}\label{eq:main}
             \log t\le C_\eps\big(\log(2+n/t)\big)^{2^k}.
\end{equation}
Consequently, for some $c_\eps>0$ and all sufficiently large $n$,
\begin{equation}\label{eq:save}
       \RS_\eps(n)\le n\,2^{-c_\eps(\log n)^\delta},
                  \qquad \delta=2^{-k}.
\end{equation}
\end{theorem}

Here $2\eps\le\delta<4\eps$. For instance, $\eps=1/100$ gives
$\delta=1/32$. For sufficiently large $n$, the same exponent
works for matchings of size $\lfloor\eps n\rfloor$, with possibly
different constants, since a small decrease in $\eps$ leaves $k$
unchanged.

\subsection*{Proof idea}

Work in the union of the matchings $M_1,\ldots,M_t$. If $V_i$
is the set of endpoints of $M_i$, then every edge has both
endpoints in exactly one $V_i$, by inducedness. For each color
$i$ we start with the full vertex set and shrink it in stages,
ending with a subset of $V_i$. We want many colors to keep
almost all their own matching edges throughout.

\paragraph{How much can one stage accomplish?}
Suppose we shrink $S_i$ to $S'_i\subseteq S_i$ for each color.
We say that an edge lies inside a set if both endpoints do.
The new sets achieve \emph{scale} $L$ if each edge lies inside
$S'_i$ for at most a $2^{-L}$ fraction of the colors. Write
$L_j$ for the target scale at stage $j$. Initially we have scale
zero. At the end we achieve scale $\log t$, since each edge lies
inside just one $V_i$.
For intermediate scales we will discard a small number of edges
from the graph, using the same remaining graph at every stage.

We describe the pairs $(v,i)$ with $v\notin S_i$ by a union of
rectangles. A rectangle $U\times I$ excludes every vertex in $U$
for each color in $I$. At each stage we intersect the current
sets with newly constructed sets, so the exclusions accumulate
by taking unions.

\paragraph{Constructing sets at a given scale.}
At a scale $L$ in the range needed for the intermediate stages,
we can use $2^{O(L)}$ rectangles. We sample vertices from the whole
graph, sharing the sample across all colors. For color $i$, whenever
a sampled vertex lies in $V_i$, we remove its neighbors. Each sample
therefore contributes just one rectangle. Inducedness ensures that
it costs at most one edge of $M_i$. A vertex with many neighbors
in $V_i$ is unlikely to remain.

With a second shared sample we remove the neighbors of sampled
vertices that remain for each color. The first sample limits
the expected number of vertices of $V_i$ removed by the second.
The second sample limits the total number of edges inside the sets,
summed over colors. Thus few edges lie inside more than $t2^{-L}$
sets. Discarding them gives scale $L$.

\paragraph{Bounding the scale when little entropy is lost.}
Choose an edge inside $S_i$ and return one of its endpoints
uniformly. Among all distributions on edges inside $S_i$, choose
one that maximizes the entropy of the returned vertex. Write
$p_i$ for the resulting vertex distribution. Suppose at least
$\eps_0 n$ edges of $M_i$ survive to the end, where $0<\eps_0<\eps$.
Choosing a uniform surviving matching edge gives entropy at least
$\log(2\eps_0 n)$. The initial entropy is at most $\log n$,
so the total loss for this color is at most
$B=\log(1/(2\eps_0))$ bits.

Consider any group of colors with at least $\eps_0 n$ edges left
per color. Suppose the old exclusions use $m$ rectangles. If for
some $0<\sigma<1/2$ every such color has $p_i(S'_i)\ge1/2+\sigma$, we prove
\[
                L=O_{B,\sigma}\big(\log^2(2+m)\big).
\]
Here $L$ is a scale achieved by the new sets on those colors.
Only the \emph{old} sets have a restriction on their number of
rectangles. We obtain this bound by comparing two estimates for
the rank of a binary matrix whose rows are grouped into matchings.
We use the matching rigidity method of Ma and Xie~\cite{MX}
and the endpoint entropy argument of Xie and Zhu~\cite{XZ}.

\paragraph{Why the exponent is $2^k$.}
Take $J=k+1$. Choose $0<\eps_0<\eps$ close enough to $\eps$
that $B<J$, then choose $\sigma>0$ so small that
$-\log(1/2+\sigma)>B/J$. For at least half the colors, we can
keep at least $\eps_0 n$ matching edges through all $J$ stages.
For each of these colors some stage loses at most $B/J$ bits.
As we show in~\eqref{eq:drop}, shrinking $S_i$ to $S'_i$ costs
at least $-\log p_i(S'_i)$ bits, so that stage must retain mass
at least $1/2+\sigma$. Some stage therefore works for at least
$t/(2J)$ colors at once. Restricting to those colors reduces the guaranteed
scale by at most $\log(2J)$.

At this stage $j$, the old exclusions are the union of the
exclusions from the earlier stages. For increasing scales and
$j>1$ this gives
\[
     \log(2+m)=O_\eps(L_{j-1})
     \qquad\Longrightarrow\qquad L_j=O_\eps(L_{j-1}^2).
\]
For $j=1$ we have $m=0$, so $L_1=O_\eps(1)$.
To contradict these bounds regardless of which stage works,
we prescribe $L_1=A\log(2+n/t)$ and $L_{j+1}=A L_j^2$ for a
large constant $A=A(\eps)$. If $\log t>2L_J$, the sampling
construction works for the first $J-1$ stages. In the last stage
we simply intersect the current sets with $V_i$, which achieves
at least scale $L_J$ without any further sampling. Hence
$\log t\le2L_J$. There are $J-1=k$ squarings, giving~\eqref{eq:main}.

Section~\ref{sec:upper} derives Theorem~\ref{th:main} from the
bound for one stage. Section~\ref{sec:entropy} proves that bound.
In Section~\ref{sec:sharp} we show that the square of $\log(2+m)$
is necessary. Taking products indexed by codewords then shows
that the rank bound is sharp up to constant factors in the exponent.

\section{From endpoint sets to the upper bound}\label{sec:upper}

Let $G=(V,E)$ be the graph whose edge set is the disjoint union
of the given matchings $M_i$, $i\in[t]=\{1,\ldots,t\}$.
Write $V_i$ for the set of endpoints of $M_i$, $N_G(v)$ for the
neighborhood of $v$, and $e(S)=|E(G[S])|$. A rectangle in a
Cartesian product is a product of subsets of the two factors.

We construct sets that keep many matching edges but limit the
number of sets containing any one edge. We then use endpoint
entropy to show that if $t$ is too large, some stage exceeds
the scale allowed by the previous sets.

\subsection{Two samples of vertices}

In their proof for $1/5<\eps<1/4$, Fox, Huang and Sudakov
\cite[Section~4]{FHS} repeatedly choose a vertex of maximum
degree in a remaining subgraph and record its neighborhood there.
They group matchings according to which of the chosen vertices
they meet. We use their observation that excluding the neighbors
of a vertex in $V_i$ destroys at most one edge of $M_i$.
We take two random lists and use neighborhoods in the original
graph $G$ for both lists.

\begin{lemma}\label{le:sample}
Let $L\ge1$, $n,t\ge 2^{6L}$ and $\log(2+n/t)\le L$.
There are sets $S_i\subseteq V$ such that
\begin{equation}\label{eq:sample}
 \sum_{i=1}^t\left(
 \frac{|M_i\setminus E(G[S_i])|}{n}+
 \frac{e(S_i)}{nt}\right)\le 5t\,2^{-2L}.
\end{equation}
The set of excluded pairs $\{(v,i):v\notin S_i\}$ is a union
of at most $2^{7L}$ rectangles in $V\times[t]$.
In particular, at most $5nt2^{-L}$ edges have both endpoints
in $S_i$ for more than $t2^{-L}$ colors.
\end{lemma}

In~\eqref{eq:sample} we divide the loss from $M_i$ by $n$
and the number of edges of \emph{all} colors inside $S_i$ by $nt$.
Thus $\sum_i e(S_i)\le5nt^2 2^{-2L}$, and
each edge in the last assertion contributes more than $t2^{-L}$
to this sum. Deleting those edges gives scale $L$.

\begin{proof}
We want the expected number of edges inside $S_i$ to be at most
$nt2^{-2L}$, with an expected loss of only $O(n2^{-2L})$ edges
of $M_i$. The second list, of length $s$, will give the bound
$n^2/s$ on the first quantity. The first list, of length $r$,
will limit the expected loss from using the second list to $sn/r$.
Accordingly we take
\[
     s=\left\lceil (n/t)2^{2L}\right\rceil,\qquad
     r=\left\lceil s\,2^{2L}\right\rceil.
\]
Draw independent lists $R\in V^r$ and $Q\in V^s$ by sampling
uniformly with replacement. Use the same lists for all colors.
When forming unions we ignore repetitions. For each $i$ put
\[
 U_i=V\setminus\bigcup_{z\in R\cap V_i}N_G(z),\qquad
 S_i=U_i\setminus\bigcup_{z\in Q\cap U_i}N_G(z).
\]
We use the same $U_i$ for all membership tests in the second
union. The excluded pairs are the union of the rectangles
$N_G(z)\times\{i:z\in V_i\}$ for $z\in R$ and
$N_G(z)\times\{i:z\in U_i\}$ for $z\in Q$.
Since $s\le 2^{3L}+1$ and $r\le s2^{2L}+1$, we have $r+s\le 2^{7L}$.

\paragraph{Loss from the matching.}
For a vertex $v$ let $d_i(v)=|N_G(v)\cap V_i|$.
A vertex in $V_i$ has exactly one neighbor in $V_i$, so the
first list destroys at most $r$ edges of $M_i$. Also,
a vertex $v$ remains in $U_i$ exactly when $R$ misses all
$d_i(v)$ neighbors of $v$ in $V_i$. Thus
\[
 \E\sum_{v\in U_i}d_i(v)
 =\sum_{v\in V}d_i(v)(1-d_i(v)/n)^r\le n^2/r ,
\]
using $z(1-z/n)^r\le n/r$ for $0\le z\le n$.
Let $X_i$ be the number of edges of $M_i$ inside $U_i$ that
are lost in passing to $S_i$. Conditional on $U_i$, each draw
$z$ in $Q$ destroys at most $d_i(z)$ matching edges if $z\in U_i$,
and none otherwise. Averaging first over $Q$ and then over $R$ gives
\[
 \E[X_i\mid U_i]\le\frac{s}{n}\sum_{v\in U_i}d_i(v),
 \qquad \E X_i\le \frac{sn}{r}\le n2^{-2L}.
\]
Since $n,t\ge 2^{6L}$, we have
$r\le n2^{4L}/t+2^{2L}+1\le 3n2^{-2L}$.
The total expected loss is at most $r+\E X_i\le 4n2^{-2L}$.

\paragraph{Edges remaining inside the set.}
Condition on $U_i$. A vertex $v\in U_i$ with $d$ neighbors in $U_i$
survives with probability $(1-d/n)^s$. Its contribution to the sum
of degrees in $G[S_i]$ is at most $d$ if it survives and zero
otherwise. Using $d(1-d/n)^s\le n/s$ and summing over $v\in U_i$
gives
\[
        \E[2e(S_i)\mid U_i]\le n^2/s\le nt2^{-2L}.
\]
Summing the two expected contributions over the colors, we see
that the expected left-hand side of~\eqref{eq:sample} is at most
$5t2^{-2L}$. Some choice of the two lists therefore satisfies
\eqref{eq:sample}.
\end{proof}

\subsection{Entropy loss when a set shrinks}

To add the losses over several stages we need a quantity that
cannot increase when we restrict the edges and stays large as long as
a large matching survives. We use the maximum entropy of a random
endpoint, following Xie and Zhu~\cite[Section~2.2]{XZ}.

For a nonempty set $D$ of undirected edges on $V$, let $\pi$ range
over probability distributions on the two orientations of the
edges of $D$ satisfying $\pi(y,z)=\pi(z,y)$. Both endpoints then
have the same distribution $p$ on $V$, given by
$p(y)=\sum_z\pi(y,z)$. Write
\[
 \Ent(p)=-\sum_{v\in V}p(v)\log p(v),\qquad
 \Phi(D)=\max_{\pi}\Ent(p),
\]
with $0\log0=0$. The maximum exists by compactness. We call $p$
an \emph{optimal endpoint distribution} for $D$ if it comes from
a maximizing $\pi$. A matching of size $r$ in $D$ gives
$\Phi(D)\ge\log(2r)$, since the uniform distribution on its $2r$
oriented edges has a uniform endpoint on $2r$ vertices.

We will use two inequalities from~\cite[eqs.~(5) and~(6)]{XZ}.
The first controls the probabilities at the endpoints of each
edge. We will use it again in Section~\ref{sec:entropy}.
For an optimal endpoint distribution $p$ for $D$,
\begin{equation}\label{eq:derivative}
      p(y)p(z)\ge 2^{-2\Phi(D)}\qquad(yz\in D).
\end{equation}
To see this, mix the distribution $\pi$ giving $p$ with the uniform distribution
on the two orientations of $yz$. If $q$ is uniform on $\{y,z\}$,
the resulting endpoint entropy is
$f(\alpha)=\Ent((1-\alpha)p+\alpha q)$ for $0\le\alpha\le1$.
If $p$ vanishes at either endpoint, $f'(0+)=+\infty$, contradicting
maximality. Otherwise differentiation gives
\[
           0\ge f'(0+)=-\tfrac12\log(p(y)p(z))-\Ent(p),
\]
which proves~\eqref{eq:derivative}.

The second inequality bounds the loss when we restrict to a
nonempty $D'\subseteq D$ with both endpoints of every edge in
$S\subseteq V$. Let $p'$ be an optimal endpoint distribution
for $D'$. Averaging $-\tfrac12\log(p(y)p(z))\le\Phi(D)$ over
a maximizing distribution for $D'$ with marginal $p'$ gives
\[
 \Phi(D)\ge -\sum_{v:p'(v)>0}p'(v)\log p(v)
           =\Ent(p')+\KL(p'\Vert p).
\]
Here $\KL(p'\Vert p)=\sum_{v:p'(v)>0}p'(v)\log(p'(v)/p(v))$.
Since $p'$ is supported on $S$, nonnegativity of relative entropy gives
\[
 0\le\KL(p'\Vert p(\,\cdot\mid S))=\KL(p'\Vert p)+\log p(S).
\]
Thus
\begin{equation}\label{eq:drop}
 \Phi(D)-\Phi(D')\ \ge\ \KL(p'\Vert p)\ \ge\ -\log p(S).
\end{equation}

A small entropy loss therefore forces the new set to retain
a large fraction of the old endpoint mass. We now state how
this limits the scale of a single \emph{refinement}, by which we
mean replacing each set $S_i$ by a subset $S'_i$. The graph $H$
may be arbitrary. In the application it will be the common graph
left after the edge deletions at all intermediate scales.

\begin{lemma}[One refinement]\label{le:refine}
Let $H$ be a graph on $n$ vertices and $\mathcal C$ a finite
nonempty set of colors. For $i\in\mathcal C$, let
$S'_i\subseteq S_i\subseteq V(H)$ and write
$D_i=E(H[S_i])$ and $D'_i=E(H[S'_i])$.
Suppose that the following hold.
\begin{itemize}
\item The set $\{(v,i):v\notin S_i\}$ is a union of at most $m$
rectangles in $V(H)\times\mathcal C$, where $m\ge0$ is an integer.
\item For some $B\ge0$ and $0<\sigma<1/2$, each $D_i$ is nonempty
and has an optimal endpoint distribution $p_i$ satisfying
\[
       \Ent(p_i)\ge\log n-B,\qquad p_i(S'_i)\ge\tfrac12+\sigma .
\]
\item For some real $L$, each edge of $H$ belongs to $D'_i$
for at most $2^{-L}|\mathcal C|$ colors $i$.
\end{itemize}
Then
\begin{equation}\label{eq:refine}
 L\ \le\ C\,\sigma^{-3}(B+2)^2\log^2(2+m)
\end{equation}
for an absolute constant $C$.
\end{lemma}

The lemma requires a rectangle description only for the old sets.
We prove it in Section~\ref{sec:entropy}. The mass threshold
determines the number of refinements we will need. For a color
with at least one edge left, a stage that fails the mass condition
costs more than $-\log(1/2+\sigma)$ bits by~\eqref{eq:drop}.
This lower bound approaches one bit as $\sigma$ decreases to zero.

\subsection{Choosing the scales}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We choose the scales so that any stage retaining enough mass
for many colors would contradict Lemma~\ref{le:refine}.
Recall that $k=\lfloor\log(1/(2\eps))\rfloor$ and put $J=k+1$.
Choose $0<\eps_0<\eps$ sufficiently close to $\eps$, then
$\sigma\in(0,1/2)$ sufficiently small, both depending only on
$\eps$, so that
\begin{equation}\label{eq:choices}
 B=\log(1/(2\eps_0))<J,\qquad
 2^{-B/J}>1/2+\sigma .
\end{equation}
The first inequality is possible since $\log(1/(2\eps))<J$.
It makes $2^{-B/J}>1/2$, giving room for the second inequality.

Let $A=A(\eps)$ be a sufficiently large constant and set
\[
   L_1=A\log(2+n/t),\qquad L_{j+1}=A L_j^2\quad(1\le j<J).
\]
We claim that $\log t\le2L_J$. Suppose instead that $\log t>2L_J$.
Since $\eps nt\le\binom n2$, we have
$\log n>2L_J-\log(1/(2\eps))$. For $j<J$ we have $L_J\ge A L_j^2$,
so $n,t\ge 2^{6L_j}$ for all these $j$.

\paragraph{A common graph for all scales.}
For $1\le j<J$, apply Lemma~\ref{le:sample} with $L=L_j$,
obtaining $S_{i,j}$. From $G$ delete the union, over these $j$,
of the edges lying inside $S_{i,j}$ for more than $t2^{-L_j}$
colors $i$. Call the resulting graph $H$. For each $i$ put
\[
 T_{i,0}=V,\qquad
 T_{i,j}=\bigcap_{\ell=1}^j S_{i,\ell}\quad(1\le j<J),\qquad
 T_{i,J}=T_{i,J-1}\cap V_i .
\]
Write $D_{i,j}=E(H[T_{i,j}])$ for $0\le j\le J$.
The intersections make the sets nested, and we use the same graph
$H$ at every stage. For $1\le j<J$, an edge of $H$ lies in
$D_{i,j}$ for at most $t2^{-L_j}$ colors, by the deletion rule
and $T_{i,j}\subseteq S_{i,j}$. The same bound holds for $j=J$
because $G[V_i]$ consists exactly of $M_i$ and $t2^{-L_J}>1$.

At each $j<J$, the last assertion of Lemma~\ref{le:sample}
accounts for at most $5nt2^{-L_j}$ edges deleted from the graph.
Each costs just one edge across all matchings. Separately, the
first term of~\eqref{eq:sample} accounts for at most $5nt2^{-2L_j}$
matching edges with an endpoint outside their own set $S_{i,j}$.
Intersecting with $V_i$ in the last stage costs no edges of $M_i$.
Thus
\[
 \sum_i |M_i\setminus D_{i,J}|
 \le 5nt\sum_{1\le j<J}(2^{-L_j}+2^{-2L_j})
 \le \tfrac12(\eps-\eps_0)nt
\]
for our choice of $A$, since $L_j\ge A$ and $J$ depends only on
$\eps$. At least $t/2$ colors therefore satisfy
$|D_{i,J}|\ge\eps_0 n$. Call these colors retained. When $J=1$,
there are no sampled sets and we simply take $H=G$.

\paragraph{A stage with small entropy loss for many colors.}
For each retained color $i$, the matching $D_{i,J}$ is contained
in every $D_{i,j}$. Hence $\Phi(D_{i,j})\ge\log(2\eps_0 n)$ and
\[
 \sum_{j=1}^J \bigl(\Phi(D_{i,j-1})-\Phi(D_{i,j})\bigr)
 \le \log n-\log(2\eps_0 n)=B .
\]
Choose for each retained color a stage with loss at most $B/J$.
By the pigeonhole principle some stage $j$ is chosen by a set
$\mathcal C$ of at least $t/(2J)$ colors. For each $i\in\mathcal C$
let $p_i$ be an optimal endpoint distribution for $D_{i,j-1}$.
Then $\Ent(p_i)\ge\log n-B$, and~\eqref{eq:drop} and
\eqref{eq:choices} give
\[
                 p_i(T_{i,j})\ge 2^{-B/J}>1/2+\sigma.
\]

\paragraph{Applying the refinement bound.}
Each edge of $H$ belongs to $D_{i,j}$ for a fraction of at most
$t2^{-L_j}/|\mathcal C|\le 2J\cdot 2^{-L_j}$ of the colors in $\mathcal C$.
Thus in Lemma~\ref{le:refine} we take
\[
       S_i=T_{i,j-1},\qquad S'_i=T_{i,j},\qquad
       L=L_j-\log(2J),\qquad i\in\mathcal C.
\]
The exclusions for $T_{i,j-1}$ are the union of those for
$S_{i,\ell}$ over $1\le\ell<j$. Restricting to $\mathcal C$
just intersects the color side of each rectangle with $\mathcal C$.
Consequently
\[
 L_j-\log(2J)\le C\sigma^{-3}(B+2)^2\log^2(2+m),
 \qquad m=\sum_{1\le\ell<j}\lfloor 2^{7L_\ell}\rfloor .
\]
If $j=1$, then $m=0$ and the right side is bounded in terms of
$\eps$ alone, contradicting $L_1\ge A$. Otherwise
$m\le J2^{7L_{j-1}}$, so $\log(2+m)\le9L_{j-1}$ for
$A\ge\log(2+J)$. This contradicts $L_j=A L_{j-1}^2$ for
sufficiently large $A$.

We have proved $\log t\le2L_J$. Since the recurrence squares
the scale $J-1=k$ times, this gives~\eqref{eq:main}. If
$t\ge\sqrt n$, it follows that
$\log(2+n/t)\ge u=c'_\eps(\log n)^\delta$ for some $c'_\eps>0$.
For $u\ge2$, this gives $n/t\ge2^u-2\ge2^{u-1}$.
If $t<\sqrt n$, the desired estimate follows by taking
$c_\eps\le1/2$, since $\delta\le1$. Applying these bounds to
the maximum possible $t$ proves~\eqref{eq:save}.
\end{proof}

\section{A refinement retaining more than half the mass}\label{sec:entropy}

We now prove Lemma~\ref{le:refine}. For each color $i\in\mathcal C$,
write $D_i=E(H[S_i])$ and $D'_i=E(H[S'_i])$ for the edges
induced by the old and new sets, respectively. The old exclusions use $m$
rectangles. We want to bound $L$ when every edge lies in $D'_i$
for at most a $2^{-L}$ fraction of the colors and the optimal
endpoint distribution $p_i$ for $D_i$ satisfies
\[
      \Ent(p_i)\ge\log n-B,\qquad p_i(S'_i)\ge1/2+\sigma.
\]

We compare two bounds on the rank of a binary matrix. Its columns
represent sequences of $d$ colors. To each column we assign rows
representing sequences of $d$ oriented edges. A row has two endpoints,
the sequences of first and second vertices of its edges. We select
the rows so that those assigned to any one column form a bipartite
matching between two copies of $V(H)^d$.

To test a row against a column, ask whether both endpoints of each
edge lie in the old set of the corresponding color. Every row passes
in its assigned column. Two properties of the test let us compare ranks.
\begin{itemize}
\item The old sets give an approximation of low rank. We can test the
two endpoints separately using the $m$ rectangles, and preserve
all the ones in the matrix.
\item The new sets let us choose many columns while limiting the
extra ones, those in columns other than a row's assigned column.
In each column a small set of endpoints will cover all the extra
ones, including those introduced by approximation. This forces
the approximating matrix to have high rank.
\end{itemize}

\subsection{Two rank bounds}

The following lower bound of Xie and Zhu quantifies the second
property. The same pair of endpoints may occur in different
classes of rows.

\begin{lemma}[Matching rigidity {\cite[Lemma~2.1]{XZ}}]\label{le:rigid}
Let $C$ be a $qM\times q$ matrix over $\F_2$, where $q,M$ are
positive integers. Partition the rows into $q$ classes of size $M$,
one assigned to each column. Let $Y,Z$ be finite sets and associate
with each row $u$ a pair of endpoints $(y_u,z_u)\in Y\times Z$.
Within each class the $y_u$ are all distinct and the $z_u$ are
all distinct.

Suppose that $C_{u,s}=1$ whenever row $u$ is assigned to column $s$.
Suppose that for some $b>0$ each column $s$ admits sets
$I_s\subseteq Y$ and $J_s\subseteq Z$, each of size at most
$M2^{-b}$, with the following property. If row $u$ is assigned
to another column and $C_{u,s}=1$, then $y_u\in I_s$ or $z_u\in J_s$.
If $b$ is sufficiently large and $\log q\ge 2b$, then
\[
                  \log\rank_{\F_2} C\ge c\sqrt{b\log q}
\]
for an absolute constant $c>0$.
\end{lemma}

Only endpoints appearing in the matrix matter, so we can always
restrict $Y$ and $Z$ to finite sets. For the upper bound we will
approximate the test on one endpoint
at a time. The approximation below, used in the proof of
\cite[Lemma~2.2]{XZ}, can change zeros to ones. The rank bound
holds for every outcome, while the error guarantee is for each
entry separately.

\begin{lemma}\label{le:poly}
Let $P$ be a finite binary matrix with row set $Y$ and column set $X$.
Suppose its zero entries form a union of at most $r$ rectangles
in $Y\times X$. For every positive integer $\ell$ there is a
random binary matrix $R$ of the same dimensions such that
\[
 \rank_{\F_2}R\le\binom{r+\ell}{\ell},\qquad
 \Pr[R_{v,i}=1]=
 \begin{cases}
  1 & \text{if }P_{v,i}=1,\\
  2^{-\ell} & \text{if }P_{v,i}=0.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Write the indicator of the $j$th rectangle as $f_j(v)g_j(i)$,
where $f_j$ and $g_j$ are the indicators of its two sides.
Pad with empty rectangles if needed. For independent uniform
bits $\zeta_{aj}$, take the following product over $\F_2$.
\[
 R_{v,i}=\prod_{a=1}^\ell
       \left(1+\sum_{j=1}^r\zeta_{aj}f_j(v)g_j(i)\right).
\]
If $P_{v,i}=1$ every factor equals one. Otherwise each factor
contains at least one uniform bit and the factors use disjoint
sets of bits. The probability that all factors equal one is
$2^{-\ell}$. Errors at different entries may be correlated.

For any choice of the bits, the product is a polynomial of degree
at most $\ell$ in the $r$ variables $f_j(v)g_j(i)$. Each monomial
factors into a function of $v$ and a function of $i$, so its
matrix has rank at most one. There are at most
$\binom{r+\ell}{\ell}$ such monomials.
\end{proof}

\subsection{Matchings between sequences of vertices}

We adapt the proof of Xie and Zhu~\cite[Lemma~2.2]{XZ}.
In their notation, take $A=U$ to be all oriented edges of $H$,
edge weights $g=0$, the all-ones matrix $F$ and $\eta=1$.
With the entropy deficit parameter increased to $\max\{B,1\}$
if necessary, their lemma permits deleting endpoint mass up to
$1/100$. This would give only $-\log(0.99)$ bits as a lower bound
on the loss when the mass condition fails. To allow deletion of up
to $1/2-\sigma$, we change how many coordinates must fail the test
for the new sets and how we weight the excluded vertices.

\begin{proof}[Proof of Lemma~\ref{le:refine}]
We can assume $\sigma L\ge8$, since otherwise $L<8/\sigma$ gives
\eqref{eq:refine} for a sufficiently large absolute constant.
Fix the instance of the lemma and let $d$ tend to infinity.
In Lemma~\ref{le:rigid} we aim for a number $q$ of columns with
$\log q=\Omega(d\sigma L)$ and an exceptional set on each side
with $b=\Omega(d\sigma^2)$.
We will compare the resulting lower bound on the logarithm of
the rank with an upper bound of $O(d(B+2)\log(2+m))$. Both
bounds grow linearly with $d$.

\paragraph{A large matching for each of many color sequences.}
For each $i$, choose a symmetric distribution $\pi_i$ on the
oriented edges of $D_i$ with endpoint distribution $p_i$ as in
the hypothesis. Put
\[
    \bar h=\frac1{|\mathcal C|}\sum_{i\in\mathcal C}\Ent(p_i),
    \qquad \xi=\sigma^2/64 .
\]
The tolerance $\xi$ will be small compared with the gain of
order $\sigma^2$ per coordinate in the covering argument.

Choose a uniform random sequence $W$ from $\mathcal C^d$.
Conditional on $W=w=(i_1,\ldots,i_d)$, draw oriented edges
$(Y_j,Z_j)$ independently from $\pi_{i_j}$. Each of the
two sequences $Y=(Y_1,\ldots,Y_d)$ and $Z=(Z_1,\ldots,Z_d)$
has conditional distribution $p_w=\bigotimes_{j=1}^d p_{i_j}$.

Call an outcome $(w,y,z)$ successful if
\begin{equation}\label{eq:typical}
 \sum_{j=1}^d\Ent(p_{i_j})\le d(\bar h+\xi),\qquad
 \max\{p_w(y),p_w(z)\}\le2^{-d(\bar h-\xi)}.
\end{equation}
The probability of success over \emph{both} the colors and the
edges tends to one. Indeed the triples $(W_j,Y_j,Z_j)$ are
independent and identically distributed. Each of
$\Ent(p_{W_j})$, $-\log p_{W_j}(Y_j)$ and $-\log p_{W_j}(Z_j)$
has expectation $\bar h$. Apply the law of large numbers to
the three sums. This uses no independence between the two
endpoints of an edge.

Call $w$ good if the conditional probability of success given
$W=w$ is at least $1/2$. For large $d$ at least half the sequences
are good, since the average conditional failure probability is
$o(1)$. For each good $w$, form a bipartite graph on two copies
of $V(H)^d$. Join $y$ to $z$ if~\eqref{eq:typical} holds and
$\pi_{i_j}(y_j,z_j)>0$ for every $j$. Take a maximal matching.
Its endpoints cover all such pairs. Each endpoint has probability at most
$2^{-d(\bar h-\xi)}$ by~\eqref{eq:typical}. If the matching has
size $h$, the union bound gives
\[
                 1/2\le 2h\,2^{-d(\bar h-\xi)}.
\]
Trim each matching to $M_0=\lceil 2^{d(\bar h-\xi)}/4\rceil$ edges.
We will use the entropy bound in~\eqref{eq:typical} to cover the
extra ones.

\paragraph{Choosing columns and deleting rows.}
When testing a row $(y,z)$ against a sequence $(i_1,\ldots,i_d)$,
we say that coordinate $j$ passes the test for the \emph{new}
sets if $y_jz_j\in D'_{i_j}$. We want fewer than $\sigma d$
coordinates to pass in every column other than the row's own.

Choose $q_0=\lfloor 2^{d\sigma L/2}\rfloor$ sequences independently and
uniformly from the good sequences. Each draw gives a separate
column, even if two draws agree. Column $a$ has sequence
$w^{(a)}$ and is assigned the $M_0$ rows $(a,y,z)$ of its matching.

Fix column $a$ and one of its rows. Consider another draw with
sequence $w=(i_1,\ldots,i_d)$. Before conditioning on the event
that the sequence is good, the probability that $y_jz_j\in D'_{i_j}$
is at most $2^{-L}$ by the hypothesis on each edge of $H$.
By independence, any given $\lceil\sigma d\rceil$ coordinates
all pass with probability at most $2^{-L\lceil\sigma d\rceil}$.
Taking a union bound over at most $2^d$ subsets, we get
$\Pr[\text{at least }\sigma d\text{ coordinates pass}]\le2^{d-\sigma Ld}$.
Conditioning on the event that the sequence is good costs a
factor of at most two, since at least half the sequences are good.

Delete a row if at least $\sigma d$ coordinates pass in any
other column. The expected fraction deleted is at most
\[
         q_0\,2^{1+d-\sigma Ld}\le 2^{1+d-d\sigma L/2}=o(1).
\]
Choose an outcome losing at most a quarter of all rows. At least
half the columns keep at least half of their rows. Retain these
columns and trim their matchings to $M=\lceil M_0/2\rceil$ rows.
For each retained row $(a,y,z)$ and retained column $s\ne a$,
fewer than $\sigma d$ coordinates now pass.

\paragraph{Covering the extra ones.}
For a retained column $s$ with sequence $w=w^{(s)}=(i_1,\ldots,i_d)$,
put a one in row $(a,y,z)$ exactly when
$y_j,z_j\in S_{i_j}$ for every $j$. This tests the old sets.
Every assigned entry ($s=a$) is one by the construction of the
matching. At an extra one ($s\ne a$), every $y_jz_j$ lies in
$D_{i_j}$, but at least $(1-\sigma)d$ of these edges lie outside
$D'_{i_j}$. Each such edge has at least one endpoint outside
$S'_{i_j}$.

Thus at least $(1-\sigma)/2$ of the $2d$ endpoint occurrences
lie outside the corresponding new sets. In comparison, if we
drew edges using the distributions $\pi_{i_j}$ of the \emph{tested}
column, the expected fraction outside would be at most
$1/2-\sigma$. We use this gap to give at least one of the two
endpoint sequences large probability under a distribution that
depends only on the tested column. There can be few such sequences.

For $I_i=V(H)\setminus S'_i$ put $a_i=p_i(I_i)\le1/2-\sigma$.
Give vertices in $I_i$ extra weight and normalize to obtain the
following distribution on vertices.
\[
 \widehat p_i(v)=
 \frac{p_i(v)2^{\sigma\ind_{I_i}(v)}}{1-a_i+a_i2^\sigma}.
\]
We use $\widehat p_i$ only to count sequences.
For $0\le a\le1$ and $x\ge0$,
$\log(1-a+a2^x)\le ax+x^2/8$ since the second derivative is
at most $(\ln 2)/4$ and the derivative at zero is $a$.
For an extra one, applying~\eqref{eq:derivative} to each
$y_jz_j\in D_{i_j}$ and using the first part of~\eqref{eq:typical}
for the good sequence $w$ gives
\[
 \log(p_w(y)p_w(z))\ge -2\sum_j\Ent(p_{i_j})
                   \ge -2d(\bar h+\xi).
\]
Each excluded endpoint contributes $\sigma$ to the logarithm
before normalization. The $2d$ normalizing factors each cost at
most $(1/2-\sigma)\sigma+\sigma^2/8$ bits. Hence for
$\widehat p_w=\bigotimes_j\widehat p_{i_j}$ we have
\begin{align*}
 \log\big(\widehat p_w(y)\widehat p_w(z)\big)
 &\ge -2d(\bar h+\xi)+(1-\sigma)d\sigma
       -2d\big((1/2-\sigma)\sigma+\sigma^2/8\big)\\
 &\ge -2d(\bar h-\sigma^2/4).
\end{align*}
It follows that $y$ or $z$ belongs to
\[
 A_s=\{v\in V(H)^d:\widehat p_w(v)\ge2^{-d(\bar h-\sigma^2/4)}\}.
\]
Since $\widehat p_w$ has total mass one, $|A_s|\le 2^{d(\bar h-\sigma^2/4)}$.

\paragraph{Approximating the test on each endpoint.}
We can now cover every extra one, but we have no useful upper
bound yet on the rank of the exact test. Define a binary matrix
$P$ with rows $y\in V(H)^d$ and the retained columns $s$ by
\[
 P_{y,s}=1\quad\Longleftrightarrow\quad
 y_j\in S_{w^{(s)}_j}\text{ for all }j.
\]
Each old exclusion rectangle $U\times I$ contributes, for
coordinate $j$, the rectangle
$\{y:y_j\in U\}\times\{s:w^{(s)}_j\in I\}$. Thus the zeros of
$P$ form a union of at most $dm$ rectangles.

Use Lemma~\ref{le:poly} with $\ell=\lceil(B+2)d\rceil$ to obtain
$R$. We use the same $R$ for both endpoints. In column $s$ the
set of false positives is
\[
 E_s=\{y\in V(H)^d:P_{y,s}=0,\ R_{y,s}=1\}.
\]
We chose $\ell$ large enough that even summing over all $n^d$
sequences gives an expected number of errors much smaller than
$M$. Indeed, $\bar h\ge\log n-B$, so
\[
          \E|E_s|\le n^d2^{-\ell}\le2^{d(\bar h-2)}.
\]
Fix an outcome of $R$ for which the average of $|E_s|$ over the
columns is at most $2^{d(\bar h-2)}$. Keep the columns with
$|E_s|\le2^{1+d(\bar h-2)}$ and their assigned rows. This
retains at least half the columns.

\paragraph{Comparing the ranks.}
On these rows and columns define the final matrix $C$ by
\[
                 C_{(a,y,z),s}=R_{y,s}R_{z,s}.
\]
All assigned entries remain one. Each extra one either was
already one in the exact test or has an endpoint in $E_s$.
Thus the set $A_s\cup E_s$ on each side covers the extra ones
in column $s$. With $b=\lfloor d\sigma^2/8\rfloor$, we have
\[
 |A_s\cup E_s|\le 2^{d(\bar h-\sigma^2/4)}+2^{1+d(\bar h-2)}
               \le M2^{-b}
\]
for large $d$, since $M\ge2^{d(\bar h-\xi)}/8$ and
$\sigma^2/4-\xi>\sigma^2/8$. Each of the two selection steps
kept at least half the columns. The final number $q$ is therefore
at least $q_0/4$, so $\log q\ge d\sigma L/3\ge 2b$ for large $d$.

Both factors in the entrywise product defining $C$ are obtained
from $R$ by restricting columns and repeating or restricting rows.
The rank of an entrywise product is at most the product of the
ranks, by multiplying rank-one expansions. Thus
Lemmas~\ref{le:rigid} and~\ref{le:poly} give, over $\F_2$,
\[
 c\sqrt{b\log q}\le\log\rank C\le 2\log\rank R
                 \le 2\log\binom{dm+\ell}{\ell}.
\]
Substituting the bounds on $b$ and $\log q$ on the left and
using $\binom{dm+\ell}{\ell}\le(e(1+dm/\ell))^\ell$ on the right
yields
\[
 c' d\sqrt{\sigma^3 L}\le C' d(B+2)\log(2+m).
\]
Dividing by $d$ and squaring proves~\eqref{eq:refine}.
\end{proof}

\section{Sharpness of the bound for one refinement}\label{sec:sharp}

A bound linear in $\log(2+m)$ in Lemma~\ref{le:refine} would allow us
to take $L_{j+1}=A L_j$ in Section~\ref{sec:upper}. We would obtain
$\log t\le K\log(2+n/t)$ for a constant $K=K(\eps)$. For large
$t$ this would imply $t^{1+1/K}\le 2n$, giving a power saving
$t=O_\eps(n^{K/(K+1)})$.

We show that the dependence on $m$ in Lemma~\ref{le:refine}
cannot be improved to $o(\log^2(2+m))$ with $B,\sigma$ fixed.
The new sets in our examples are the exact endpoint sets of
induced matchings, and we can make the fraction of the old
endpoint mass they retain arbitrarily close to one.

\begin{theorem}\label{th:sharp}
There is an absolute $a>0$ such that for every fixed $0<\eta<1/2$
and all sufficiently large integers $d$, there is a bipartite graph
$G$ on $n$ vertices whose edges partition into $t$ induced matchings
$M_s$, each of size at least $an$, where
\[
          \log n=\tfrac12 d\log d+O(d),\qquad \log t=\Theta(d).
\]
Writing $V_s$ for the endpoints of $M_s$, there are sets
$S_s\subseteq V(G)$ such that, for every color $s$,
\[
 V_s\subseteq S_s,\qquad |S_s\setminus V_s|\le\eta n,\qquad
 p_s(V_s)\ge 1-\eta
\]
for every optimal endpoint distribution $p_s$ for $E(G[S_s])$.
The pairs $(v,s)$ with $v\notin S_s$ form a union of at most
$2^{O_\eta(\sqrt d)}$ rectangles in the product of the vertex
set and the color set.
\end{theorem}

To see why Theorem~\ref{th:sharp} makes~\eqref{eq:refine} sharp,
take $H=G$ and $S'_s=V_s$. The matching $M_s$ gives
$\Ent(p_s)\ge\log(2an)$, so we can take $B=\log(1/(2a))$ and
$\sigma=1/2-\eta$. Every edge lies in exactly one $G[V_s]$, so
$L=\log t=\Theta(d)$ is attainable. For the minimum number $m$
of rectangles describing the old exclusions, Theorem~\ref{th:sharp}
gives $\log^2(2+m)=O_\eta(L)$. Lemma~\ref{le:refine} gives the
reverse inequality up to a constant.

A power saving for fixed $\eps>0$ would follow if we could rule
out sequences of graphs with $\log(n/t)/\log t\to0$.
Theorem~\ref{th:sharp} leaves this question open, since its
graphs have $\log(n/t)/\log t\to\infty$.

\subsection{Testing inner products with rectangles}

In the construction we first build matchings on two copies
of a set of lattice points. To decide if a vertex is an endpoint
of a given matching, we have to check whether a translated point
lies between two concentric spheres. Each boundary comparison
can be written as the sign of an inner product between a vector
depending only on the vertex and one depending only on the
color. We approximate these comparisons by rectangles. The error
bound is for each pair separately and requires a gap from the
boundary.

\begin{lemma}\label{le:gap}
Let $(u_x)_{x\in X}$ and $(v_s)_{s\in T}$ be finite families of
unit vectors in the same real Euclidean space. For $0<\tau,\rho<1/2$
there is a random union of at most $2^{O_\rho(1/\tau)}$ rectangles
in $X\times T$ such that for every $(x,s)$ the probability of
membership is at least $1-\rho$ if $\ip{u_x}{v_s}\ge\tau$ and
at most $\rho$ if $\ip{u_x}{v_s}\le-\tau$.
\end{lemma}
\begin{proof}
For a standard Gaussian vector $g$, the signs of $\ip{g}{u_x}$
and $\ip{g}{v_s}$ agree with probability
$p=1/2+\arcsin(\ip{u_x}{v_s})/\pi$, by rotational invariance.
In one trial, require agreement for $k$ independent Gaussian
vectors. This has probability $p^k$. The accepted pairs form
a union of $2^k$ rectangles, one for each common sign string.

Take the union over $2^k$ independent trials, using at most
$4^k$ rectangles. If $\ip{u_x}{v_s}\le-\tau$, the acceptance
probability is at most $2^kp^k\le(1-2\tau/\pi)^k$. If
$\ip{u_x}{v_s}\ge\tau$, the rejection probability is at most
$(1-p^k)^{2^k}\le\exp(-(1+2\tau/\pi)^k)$. Both bounds are at
most $\rho$ for $k=\lceil C_\rho/\tau\rceil$ with $C_\rho$
sufficiently large.
\end{proof}

\subsection{Translations on a thin shell}

Following Fischer et al.~\cite[proof of Theorem~16]{FLN}, we use
two copies of a lattice set and a translation for each color.
They organize the lattice points into strips. We use a thin
spherical shell and choose well-separated sign vectors as
translations. The shell restricts the directions of edges
between the two sets of endpoints of a color. Separation then
excludes edges of every other color.

\paragraph{Choosing a shell.}
We need many pairs of points in the shell for each translation.
We also want few translated points near either boundary, where
Lemma~\ref{le:gap} gives no error guarantee.
Put $w=1/4$ and $r(x)=\|x\|^2/d$ for $x\in\Z^d$.
For a real number $h\in[d/2,2d]$, set
\[
 X_h=\{x\in\Z^d:h\le r(x)\le h+w\}.
\]
For $s\in\{-1,1\}^d$ and a boundary width $\gamma>0$ write
\begin{align*}
 N_h&=|X_h|,\qquad P_h=|\{x\in X_h:x+s\in X_h\}|,\\
 U_h&=|\{x\in X_h:
           \dist(r(x+s),\{h,h+w\})\le\gamma\}|.
\end{align*}
Coordinate reflections show that $N_h,P_h,U_h$ do not depend on
$s$. Here $P_h$ is the size of a matching before we trim it, and
$U_h$ is the number of starting points whose translates are
close to a boundary.

\begin{lemma}\label{le:shell}
There is an absolute $a_0>0$ such that for each $\lambda>0$ there
is a $\gamma=\gamma(\lambda)>0$ with the following property.
For every sufficiently large $d$ there is an $h\in[d/2,2d]$ with
\[
       P_h\ge a_0 N_h,\qquad U_h\le\lambda N_h,\qquad
       \log N_h=\tfrac12 d\log d+O(d).
\]
\end{lemma}
\begin{proof}
We average over $h$ with weight $e^{-h/2}$. A point $x$ belongs to
$X_h$ only for $r(x)-w\le h\le r(x)$, where this weight is within
a constant factor of $e^{-r(x)/2}$. The latter weight makes the
coordinates of $x$ independent, so we can use it to estimate
how often $x$ and $x+s$ fit in the same shell.

Put $Z=\sum_{x\in\Z^d} e^{-r(x)/2}$ and sample $x$ with probability
$e^{-r(x)/2}/Z$. The variables $Y_i=x_i/\sqrt d$ are independent
and identically distributed. By Riemann sums for the Gaussian
density and its moments, they have mean zero, variance tending
to one and bounded fourth moment. Also
$Z=(\sqrt{2\pi d}\,(1+o(1)))^d$. It follows that
\[
 \frac{r(x)}d=\frac1d\sum_iY_i^2\xrightarrow{\Pr}1,\qquad
 \frac{\ip{x}{s}}d=\frac1{\sqrt d}\sum_i s_iY_i
                         \ \Longrightarrow\ \mathcal N(0,1).
\]
The first assertion follows from Chebyshev's inequality.
For the second, the sum of the fourth moments of $s_iY_i$
divided by the squared variance of their sum is $O(1/d)$,
so the Lyapunov central limit theorem applies.

The event $3d/4\le r(x)\le 3d/2$ has probability tending to one.
The event
\[
      |r(x+s)-r(x)|=|1+2\ip{x}{s}/d|\le w/2
\]
has probability tending to a positive constant, since it restricts
$\ip{x}{s}/d$ to an interval of positive length. Thus both events
hold together with probability bounded below by an absolute
constant.

Integrate over $[d/2,2d]$ with $d\nu=e^{-h/2}\,dh$. For each $x$
satisfying both events, the intervals of $h$ for which $x$ and
$x+s$ lie in $X_h$ overlap in length at least $w/2$. On this
overlap $h\le r(x)$, so $e^{-h/2}\ge e^{-r(x)/2}$. For the upper
bounds, $x\in X_h$ implies $e^{-h/2}\le e^{w/2}e^{-r(x)/2}$,
and the two boundary intervals for $r(x+s)$ have total length
at most $4\gamma$. Summing over $x$, for absolute $c,C>0$ we get
\[
 \int P_h\,d\nu\ge cZ,\qquad \int N_h\,d\nu\le CZ,\qquad
 \int U_h\,d\nu\le C\gamma Z .
\]
Take $a_0=c/(4C)$ and choose $\gamma$ so small that
$C\gamma/\lambda\le c/4$. Then
\[
 \int(P_h-a_0N_h-\lambda^{-1}U_h)\,d\nu\ge cZ/2.
\]
As $\nu([d/2,2d])\le2$, some $h$ has the integrand at least $cZ/4$.
For this $h$, we have $P_h\ge a_0N_h$ and
$U_h\le\lambda P_h\le\lambda N_h$. Also
$cZ/4\le P_h\le N_h\le e^{(2d+w)/2}Z$, which gives the stated
estimate on $\log N_h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
We first construct many induced matchings, then approximate their
endpoint sets by the tests in Lemma~\ref{le:gap}. We will trim
the matchings to ensure that the approximations contain all the
remaining endpoints.

\paragraph{Choosing the translations.}
Take $\lfloor 2^{c_1d}\rfloor$ sign vectors in $\{-1,1\}^d$ with
pairwise inner products at most $d/2$. For two independent uniform
sign vectors the probability of violating this condition is at
most $e^{-d/8}$ by Hoeffding's inequality. A union bound gives the
desired family for a sufficiently small absolute $c_1>0$.

Apply Lemma~\ref{le:shell} with $0<\lambda<1/2$ to be chosen in
terms of $\eta$. On two copies of $X_h$, with $n=2N_h$ vertices
in total, use the pairs $(x,x+s)$ of shell points for each
chosen color $s$. Each color gives a matching of size
$P_h\ge a_0 n/2$. The displacement of an edge determines its
color, so the matchings are edge-disjoint. Denote the endpoint
set of color $s$ before trimming by $W_s$.

A left endpoint $x$ of color $s$ has
$r(x+s)-r(x)=1+2\ip{x}{s}/d\le w$. A right endpoint $y$ has
$r(y-s)-r(y)=1-2\ip{y}{s}/d\le w$. Thus
\[
       \ip{x}{s}/d\le -(1-w)/2,\qquad
       \ip{y}{s}/d\ge (1-w)/2.
\]
If an edge of a chosen color $j$ joins such endpoints, then
$j=y-x$ satisfies $\ip{j}{s}\ge(1-w)d>d/2$. The separation of
our colors forces $j=s$, proving inducedness.

\paragraph{Approximating the endpoint sets before trimming.}
On the left, $x\notin W_s$ if and only if $h-r(x+s)>0$ or
$r(x+s)-(h+w)>0$. To test these inequalities, use
\[
 r(x+s)-b=\ip{(2x/d,\,r(x)+1-b)}{(s,1)},
                  \qquad b\in\{h,h+w\},
\]
reversing the sign for $b=h$. The first vector has norm at most
$5$ for large $d$, since $h\le2d$ and $|r(x)-b|\le w$.
The second has norm $\sqrt{d+1}$. After normalization, whenever
$r(x+s)$ is more than $\gamma$ from both boundaries the two
inner products have absolute value at least
$\tau=\gamma/(5\sqrt{d+1})$. Apply Lemma~\ref{le:gap} to each
test with $\rho=\lambda$. For a right vertex $y$ use $r(y-s)$
in place of $r(x+s)$.

Use a single family of tests for all colors. Each test uses
rectangles on its own side of the bipartition. Declare $v\notin S_s$
if a test accepts $(v,s)$. The union of the four families uses at
most $2^{O_\lambda(\sqrt d)}$ rectangles, since $\gamma$ depends
only on $\lambda$. For a given vertex only two tests apply, so the
probability of an error away from the boundaries is at most
$2\lambda$. On each side at most $U_h\le\lambda N_h$ vertices
are near a boundary. Even allowing an error at every such vertex,
we get
\[
              \E|S_s\triangle W_s|\le3\lambda n
\]
for each color $s$, where the expectation is over the tests.
Thus some choice of the tests gives an average of at most
$3\lambda n$ over the colors. Fix one such choice and retain
the colors with $|S_s\triangle W_s|\le6\lambda n$. At least
half the colors remain, so their number is $t=2^{\Theta(d)}$.

\paragraph{Trimming and entropy.}
For each retained color $s$, let $M_s$ consist of the edges of
that color with both endpoints in $S_s$, and let $V_s$ be their
endpoints. We lose at most $|W_s\setminus S_s|\le6\lambda n$
edges. Hence $|M_s|\ge an$ for $a=a_0/4$ if $6\lambda\le a_0/4$.
We have $V_s\subseteq S_s$. Each vertex of $S_s\setminus V_s$
either lies outside $W_s$ or has lost its matching partner.
In the latter case its partner is a distinct vertex of
$W_s\setminus S_s$. This gives $|S_s\setminus V_s|\le12\lambda n$.
Restricting the color side of each rectangle preserves the
bound on the number of rectangles.

Let $G$ be the union of the trimmed matchings. Any optimal
endpoint distribution $p_s$ for $E(G[S_s])$ has
$\Ent(p_s)\ge\log(2an)$ by the matching $M_s$. Put
$u=p_s(S_s\setminus V_s)$. If $u>0$, first specifying whether
the endpoint lies in $S_s\setminus V_s$ gives
\begin{align*}
 \log(2an)\le\Ent(p_s)
 &\le H_2(u)+(1-u)\log n+u\log(12\lambda n)\\
 &\le 1+\log n+u\log(12\lambda),
\end{align*}
where $H_2(u)$ is the entropy of a Bernoulli random variable
with parameter $u$. Thus $u\le\eta$ if
$\log(1/(12\lambda))\ge(1+\log(1/(2a)))/\eta$.
Choose $\lambda$ to satisfy this inequality, $12\lambda\le\eta$
and $6\lambda\le a_0/4$. Since $a_0$ is absolute, this choice
depends only on $\eta$, giving all the assertions.
\end{proof}

\subsection{Sharpness of the matching rigidity bound}\label{sec:rank}

We now use Theorem~\ref{th:sharp} to construct matrices attaining
the lower bound of Lemma~\ref{le:rigid} up to a constant factor
in the logarithm of the rank. Recall that there are $q$ columns,
each assigned a matching of $M$ rows. In each column the extra
ones must be covered by at most $M2^{-b}$ endpoints on each side.
Under these conditions the lower bound is
$\log\rank C=\Omega(\sqrt{b\log q})$ for large $b$ and
$\log q\ge2b$. All ranks in this subsection are over $\F_2$.

We first build a matrix for which a small constant fraction of
the endpoints suffices. To make this fraction exponentially small,
we take products of matchings indexed by the words of a code.

\begin{theorem}\label{th:tight}
For all sufficiently large integers $d,k$ there is a matrix $C$
as in Lemma~\ref{le:rigid} with
\[
 \log q=\Theta(kd),\qquad b=k,\qquad
 \log M=\Theta(kd\log d),\qquad
 \log\rank C=O(\sqrt{b\log q}).
\]
The rows can be identified with edges $(x,y)$, with the assigned
classes forming edge-disjoint induced matchings in their union.
There are matrices $F$ and $G$ with the same columns as $C$ and
with rows indexed by left and right endpoints, respectively, such
that
\[
 C_{(x,y),s}=F_{x,s}G_{y,s},\qquad
 \log\rank F,\ \log\rank G=O(\sqrt{b\log q}).
\]
\end{theorem}
\begin{proof}
Take the graph of Theorem~\ref{th:sharp} with $\eta$ a sufficiently
small absolute constant. We use $V_s\subseteq S_s$,
$|S_s\setminus V_s|\le\eta n$ and the description of the exclusions
by $m\le2^{O_\eta(\sqrt d)}$ rectangles.
Apply Lemma~\ref{le:poly} to $P_{v,s}=\ind_{S_s}(v)$ with $r=m$
and $\ell=u$ for a sufficiently large constant integer $u$.
The resulting matrix $B$ has rank at most
$\binom{m+u}{u}\le(1+m)^u$, since every monomial of degree at
most $u$ can be represented as a product of $u$ factors chosen
from the variables and the constant one. The entry $B_{v,s}$ is
always one on $S_s$ and is one with probability $2^{-u}$ outside.

Fix a realization with at most $2^{-u}n$ false positives per
column on average, and retain the columns with at most $2^{1-u}n$
false positives. At least half remain. Trim each corresponding
matching to $M_0=\lceil an\rceil$ edges, denoting the trimmed
matching by $M_s^*$. Use the endpoint set $V_s$ \emph{before}
this last trim to define
\[
 E_s=\{v:B_{v,s}=1,\ v\notin V_s\},\qquad
 |E_s|\le |S_s\setminus V_s|+2^{1-u}n\le(\eta+2^{1-u})n.
\]
If an edge $(x,y)$ of another color satisfies $B_{x,s}=B_{y,s}=1$,
at least one endpoint belongs to $E_s$, since inducedness rules
out both endpoints being in $V_s$.

\paragraph{Products indexed by codewords.}
We want distinct columns to differ in at least half their
coordinates, so that the preceding observation applies in many
positions at once. Use the remaining $t_0=2^{\Theta(d)}$ colors
as an alphabet. Greedy packing gives a code of length $k$ and
minimum Hamming distance at least $k/2$ with
$q\ge t_0^{k/2}/2^k$ words. Indeed, each choice rules out at
most $2^k t_0^{k/2}$ words at distance less than $k/2$.

For each codeword $\mathbf s=(s_1,\ldots,s_k)$ take the matching
of pairs $(x,y)$ of endpoint sequences satisfying
$(x_i,y_i)\in M_{s_i}^*$ for all $i$. This gives $M=M_0^k$ edges.
If a codeword $\mathbf t$ differs from $\mathbf s$ at position
$i$, no edge of $M_{t_i}^*$ joins two endpoints of $M_{s_i}^*$,
by inducedness. Thus no edge of the product matching for
$\mathbf t$ joins two endpoints of the one for $\mathbf s$.
The product matchings are edge-disjoint and induced in their union.

Use the codewords as columns. On the left and right endpoint
sequences, respectively, define
\[
 F_{x,\mathbf s}=\prod_{i=1}^k B_{x_i,s_i},\qquad
 G_{y,\mathbf s}=\prod_{i=1}^k B_{y_i,s_i}.
\]
Both matrices are restrictions of $B^{\otimes k}$ and have rank
at most $(1+m)^{uk}$. On the rows of the product matchings put
$C_{(x,y),\mathbf s}=F_{x,\mathbf s}G_{y,\mathbf s}$. Every row
has a one in its assigned column. Multiplying rank-one expansions
gives $\rank C\le\rank(F)\rank(G)\le(1+m)^{2uk}$.

\paragraph{Covering the extra ones.}
For an extra one in column $\mathbf s$, the row's assigned codeword
differs from $\mathbf s$ in at least $k/2$ positions. In each
such position $i$, we have $x_i\in E_{s_i}$ or $y_i\in E_{s_i}$.
On each side take the set of all endpoint sequences $v$ with
$v_i\in E_{s_i}$ in at least $k/4$ positions. These two sets
therefore cover every extra one in this column.

We must compare the sizes of these sets with $M=M_0^k$, although
the ambient space on either side can have up to $n^k$ sequences.
Since $a$ in Theorem~\ref{th:sharp} is independent of $\eta$,
we can choose $\eta$ small and $u$ large at the outset so that
$2(\eta+2^{1-u})^{1/4}\le a/2$.
There are at most $2^k$ ways to specify $\lceil k/4\rceil$
exceptional positions, so on either side the size is at most
\[
 2^k(\eta+2^{1-u})^{k/4}n^k\le (an/2)^k\le 2^{-k}M .
\]
This gives $b=k$. Finally, $\log M=k\log M_0=\Theta(kd\log d)$
and $\log q=\Theta(kd)\ge2k$ for large $d$. The logarithms of
all three ranks are at most $2uk\log(1+m)=O(k\sqrt d)
=O(\sqrt{b\log q})$.
\end{proof}

\paragraph{Formal verification.}
The accompanying Lean~4 project proves the statements of all three
theorems and all six lemmas, using mathlib and the Lean appendix
of Xie and Zhu~\cite{XZ}. The Lean proof of Theorem~\ref{th:sharp}
uses a different lattice construction and tests membership by
sampling coordinates. The project proves Lemmas~\ref{le:gap}
and~\ref{le:shell} separately, using random signs and finite sums
over lattice points, respectively. See \texttt{anc/README.md} for
the corresponding Lean declarations and verification instructions.

\paragraph{Use of AI.}
The human contributor posed the problem and directed the search
for a stronger upper bound. OpenAI Codex developed the bounds
and proofs, searched the literature, drafted and revised the
manuscript, and wrote and tested the Lean proofs of the new results.
No independent human verification of the proofs is claimed.

\end{document}